\documentclass[12pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,citecolor=black,linkcolor=black,urlcolor=blue]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}

\numberwithin{equation}{section}

\newcommand{\SR}{\operatorname{SR}}
\newcommand{\iv}[1]{[#1]}
\newcommand{\twelvesplit}{167}
\newcommand{\twelvelow}{168}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\mask}{\mu}
\newcommand{\refl}{\rho}

\newcommand{\Full}{\mathcal{S}}

\newcommand{\rec}[1]{\textsf{#1}}
\newcommand{\tb}[1]{{\bfseries\boldmath #1}}

\newcommand{\cBytes}{$59{,}193{,}540$}          
\newcommand{\cTasks}{$42{,}761$}             
\newcommand{\cNodes}{$25{,}900{,}893$}          
\newcommand{\cLeaves}{$30{,}083{,}133{,}082$} 
\newcommand{\cRows}{
$(5)$ & $8\times12+7$ & $1{,}645$ & $1{,}237{,}453$ & $0$\\
$(4,1)$ & $7\times12+11+8$ & $3{,}101$ & $9{,}229{,}629$ & $0$\\
$(3,2)$ & $7\times12+10+9$ & $3{,}101$ & $9{,}229{,}629$ & $0$\\
$(3,1,1)$ & $6\times12+11+11+9$ & $5{,}333$ & $2{,}657{,}151$ & $27{,}995$\\
$(2,2,1)$ & $6\times12+11+10+10$ & $5{,}333$ & $2{,}657{,}151$ & $27{,}995$\\
$(2,1,1,1)$ & $5\times12+3\times11+10$ & $9{,}128$ & $332{,}127$ & $445{,}738{,}836$\\
$(1,1,1,1,1)$ & $4\times12+5\times11$ & $15{,}120$ & $557{,}753$ & $29{,}637{,}338{,}256$\\}
\newcommand{\cCheckCPU}{$2{,}000$}       
\newcommand{\cSearchCPU}{$810$}      

\title{The Sidon--Ramsey numbers \texorpdfstring{$\SR(9)$}{SR(9)}, \texorpdfstring{$\SR(10)$}{SR(10)} and \texorpdfstring{$\SR(11)$}{SR(11)}}
\author{Zachary Frazier\thanks{Independent Researcher, Seattle, WA, USA
  (\texttt{zach@zacharyfrazier.org}; ORCID \href{https://orcid.org/0009-0007-7212-9769}{0009-0007-7212-9769}).}}
\date{}

\begin{document}

\maketitle

\begin{abstract}
A Sidon set is a set of integers whose pairwise differences are all distinct. Up to translation it is a
Golomb ruler. The Sidon--Ramsey number $\SR(k)$ is the least $n$ such that $\{1,\dots,n\}$ cannot be
partitioned into $k$ Sidon sets. We get lower bounds by exhibiting partitions and upper bounds by an
exhaustive computer search, made feasible by pruning rules. When the search is small enough, it writes a
certificate that an independent checker verifies.

Rold\'an-Pensado, Raggi and Garibay recently showed $103\le\SR(9)\le109$, $119\le\SR(10)\le132$ and
$134\le\SR(11)\le158$. Stevens and Yang have announced $\SR(8)=83$, and Yang has announced
$\SR(9)=103$, using searches that produce no certificate. None of these results has been refereed yet.
We give a certified proof that $\SR(9)=103$. The checker shares no code with the search, and we prove
that if it accepts the certificate, the result holds. We also prove $\SR(10)=122$, using a new partition
of $\{1,\dots,121\}$ and a search based on a cost-ordered rule due to Stevens. That search writes no
certificate. A weaker bound of $\SR(10)\le125$ is certified. In the same way we prove $\SR(11)=146$, with a
new partition of $\{1,\dots,145\}$ and a search that writes no certificate. A partition of
$\{1,\dots,\twelvesplit\}$ into twelve Sidon sets gives $\SR(12)\ge\twelvelow$. The partitions, the basic
checking algorithm and the search rules are verified in Lean~4.

\end{abstract}

\section{Introduction}\label{sec:intro}

A \emph{Sidon set} is a set of integers in which the positive differences $b-a$ ($a<b$) of its elements
are all distinct (equivalently, the sums of any two, not necessarily distinct, elements are distinct).
Asymptotically, a Sidon subset of $\{1,\dots,n\}$ has at most $(1+o(1))\sqrt n$
elements~\cite{ErdosTuran1941}, so a partition of $\{1,\dots,n\}$ into $k$ Sidon sets is impossible once
$n\ge(1+o(1))k^2$. The Sidon--Ramsey number $\SR(k)$ asks for the exact threshold for each $k$.
Write $\iv n=\{1,\dots,n\}$. A \emph{$k$-split} of $\iv n$ is a partition of $\iv n$ into at most $k$
Sidon sets, which we call its \emph{classes}. Allowing fewer than $k$ classes changes nothing for
$n\ge k$: a point can be moved from a class with two or more points into a new class of its own, and
both classes stay Sidon.

\begin{definition}
For $k\ge1$, $\SR(k)$ is the least positive integer $n$ such that $\iv n$ has no $k$-split.
\end{definition}

A $k$-split of $\iv{n+1}$ restricts to a $k$-split of $\iv n$, because a subset of a Sidon set is
Sidon. Hence
\begin{equation}\label{eq:monotone}
  \iv{N}\text{ has a $k$-split}\implies \SR(k)\ge N+1,\qquad
  \iv{N}\text{ has no $k$-split}\implies \SR(k)\le N .
\end{equation}

Espinosa-Garc\'ia, Montejano, Rold\'an-Pensado and Su\'arez~\cite{EMRS2024} proved that
$k^2-O(k^{1.525})\le\SR(k)\le k^2+1.996\,k^{3/2}+O(k)$. \Cref{tab:history} lists the exact values and
bounds for $k\ge6$. The upper bounds of Rold\'an-Pensado, Raggi and Garibay~\cite{RRG2026} combine slack
counting, an enumeration of rigid sets and integer weights from linear programs, all checked in exact
arithmetic. Their lower bound $\SR(9)\ge103$ comes from the partition of $\iv{102}$ reproduced in
\cref{tab:split102}. Stevens~\cite{Stevens2026} records that M.~Rakhmanov obtained $\SR(8)=83$
independently. Yang~\cite{Yang2026} prints the source code of his search in the paper. The computation is
not formalised and writes no certificate. Our proofs use none of the results announced since~\cite{RRG2026}.

\begin{table}[ht]
\centering\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r@{\hspace{6pt}}r@{}c@{}l@{\hspace{8pt}}ll>{\raggedright\arraybackslash}p{0.30\textwidth}@{}}
\toprule
$k$ & \multicolumn{3}{c}{result} & reference & year & method\\
\midrule
$\le5$ & & \multicolumn{2}{l}{exact values} & Liang et al.~\cite{LLXX2013} & 2013 & exhaustive search\\
\midrule
$6$ &  & $\SR(6)$ & ${}=51$ & Espinosa-Garc\'ia, Pellicer~\cite{EP2026} & 2026 & exhaustive search\\
\midrule
$7$ &  & $\SR(7)$ & ${}=66$ & Espinosa-Garc\'ia, Pellicer~\cite{EP2026} & 2026 & exhaustive search\\
\midrule
$8$ &  & $\SR(8)$ & ${}\le86$ & Espinosa-Garc\'ia, Pellicer~\cite{EP2026} & 2026 & search\\
 & $82\le{}$ & $\SR(8)$ & ${}\le86$ & Rold\'an-Pensado et al.~\cite{RRG2026}$^*$ & 2026 & partition, LP-weighted counting\\
 &  & $\SR(8)$ & ${}=83$ & Stevens~\cite{Stevens2026}$^*$ & 2026 & uncertified search\\
 &  & $\SR(8)$ & ${}=83$ & Yang~\cite{Yang2026}$^*$ & 2026 & uncertified search\\
\midrule
$9$ &  & $\SR(9)$ & ${}\le111$ & Espinosa-Garc\'ia, Pellicer~\cite{EP2026} & 2026 & search\\
 & $103\le{}$ & $\SR(9)$ & ${}\le109$ & Rold\'an-Pensado et al.~\cite{RRG2026}$^*$ & 2026 & partition, LP-weighted counting\\
 &  & $\SR(9)$ & ${}\le108$ & Shmalo~\cite{Shmalo2026}$^*$ & 2026 & no split of $\iv{108}$ into $12$-sets\\
 &  & $\SR(9)$ & ${}=103$ & Yang~\cite{Yang2026}$^*$ & 2026 & uncertified search\\
 &  & \tb{$\SR(9)$} & \tb{${}=103$} & \tb{this paper$^*$} & \tb{2026} & \tb{search, checked certificate}\\
\midrule
$10$ & $119\le{}$ & $\SR(10)$ & ${}\le132$ & Rold\'an-Pensado et al.~\cite{RRG2026}$^*$ & 2026 & partition, LP-weighted counting\\
 &  & \tb{$\SR(10)$} & \tb{${}\le125$} & \tb{this paper$^*$} & \tb{2026} & \tb{search, checked certificate}\\
 &  & \tb{$\SR(10)$} & \tb{${}=122$} & \tb{this paper$^*$} & \tb{2026} & \tb{new partition, uncertified search}\\
\midrule
$11$ & $134\le{}$ & $\SR(11)$ & ${}\le158$ & Rold\'an-Pensado et al.~\cite{RRG2026}$^*$ & 2026 & partition, LP-weighted counting\\
 &  & \tb{$\SR(11)$} & \tb{${}=146$} & \tb{this paper$^*$} & \tb{2026} & \tb{new partition, uncertified search}\\
\midrule
$12$ & $155\le{}$ & $\SR(12)$ & ${}\le185$ & Rold\'an-Pensado et al.~\cite{RRG2026}$^*$ & 2026 & partition, LP-weighted counting\\
 & \tb{$\twelvelow\le{}$} & \tb{$\SR(12)$} & & \tb{this paper$^*$} & \tb{2026} & \tb{new partition}\\
\bottomrule
\end{tabular}
\caption{Values and bounds of $\SR(k)$, by $k$ and year. Rows in bold are the results of this paper. $^*$: not refereed.}
\label{tab:history}
\end{table}

\begin{theorem}\label{thm:main}
$\SR(9)=103$.
\end{theorem}

\begin{theorem}\label{thm:ten}
$\SR(10)=122$.
\end{theorem}

\begin{theorem}\label{thm:eleven}
$\SR(11)=146$.
\end{theorem}

The lower bound in \cref{thm:main} is the partition of~\cite{RRG2026}. The partition of $\iv{121}$ that
gives the lower bound in \cref{thm:ten} is new (\cref{tab:split121}). The upper bound in \cref{thm:main}
and the bound $\SR(10)\le125$ are proved by a search that writes a certificate, which an independent
program verifies. We prove that its acceptance implies the bound. The upper bound in \cref{thm:ten} is
proved by a search for $\iv{122}$ with faster leaf rules that writes no certificate, so it also rests on
the correctness of the search program. \Cref{thm:eleven} rests on a new partition of $\iv{145}$ and a
search that likewise writes no certificate.

The search rests on a counting argument. For $86\le n\le106$ the largest Sidon subset of $\iv n$ has $12$
elements (\cref{sec:prelim}). Nine such sets hold at most $108$ points, so in a partition of $\iv{103}$
into nine Sidon sets at least four classes have exactly $12$ elements. Each of them is a translate of a
$12$-mark Golomb ruler, and $\iv{103}$ contains only $79{,}808$ such translates. The search therefore
chooses these classes first, as whole sets, and only then asks whether the remaining points can be split
into the smaller classes. This approach follows Rold\'an-Pensado, Raggi and
Garibay~\cite[Sections~2.3, 4 and~5.5]{RRG2026}.

\Cref{sec:prelim} collects facts about Golomb rulers. \Cref{sec:reduction} describes the search, its
pruning rules and its certificate. The exact rules, and the proofs that they never discard a partition,
are in \cref{app:rules}. \Cref{sec:heuristic} gives a heuristic count of splits that predicts each
known value. \Cref{sec:results} reports the computations for nine, ten and eleven classes and the
formal verification in Lean~4.

\section{Preliminaries}\label{sec:prelim}

A \emph{Golomb ruler} with $r\ge1$ marks is a Sidon set of $r$ nonnegative integers whose least element is
$0$. Its \emph{length} is its largest element, and $G(r)$ is the least length of an $r$-mark Golomb
ruler. For a finite nonempty set $A\subset\mathbb Z$, write $\spn A=\max A-\min A$.

Translation preserves differences, so an $r$-mark ruler of length $\ell\le n-1$ can be placed at any of
$n-\ell$ positions in $\iv n$, and every $r$-element Sidon subset of $\iv n$ arises this way. In
particular, every $r$-element Sidon set has span at least $G(r)$, and $\iv n$ contains one if and only if
$G(r)\le n-1$.

The values of $G(r)$ below are classical. Dimitromanolakis~\cite[Tables~2.1--2.2 and
Section~2.5]{Dimitromanolakis2002} gives their history and the optimal rulers. Robinson~\cite{Robinson1979}
determined $G(12)=85$ and $G(13)=106$, Shearer~\cite{Shearer1990} determined $G(14)=127$ (and $G(15)$,
$G(16)$), and the code of~\cite{RRG2026} recomputes them for $r\le16$.
\begin{center}
\begin{tabular}{l*{14}{c}}
\toprule
$r$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14\\
$G(r)$ & 0 & 1 & 3 & 6 & 11 & 17 & 25 & 34 & 44 & 55 & 72 & 85 & 106 & 127\\
\bottomrule
\end{tabular}
\end{center}

So the largest Sidon subset of $\iv n$ has $12$ elements for $86\le n\le106$ and $13$ elements for
$107\le n\le127$. This explains the method, but the certified proofs do not rely on the table. The
checker finds the largest size, and every Sidon set it needs, by its own search
(\cref{sec:rulers,sec:cert}). It finds size $12$ for $n=103$ and $13$ for $125\le n\le127$. Our
enumerator, which uses no value of $G$, also confirms $G(12)=85$ and $G(13)=106$, and the checker's run
for $n=127$ confirms $G(14)\ge127$.

\section{The search}\label{sec:reduction}

Fix $k$, the number of classes, and $n$, and let $M$ be the largest size of a Sidon subset of $\iv n$.
If $kM<n$ then $\iv n$ has no $k$-split. Otherwise the search decides whether $\iv n$ has a $k$-split.
This section describes it in outline. \Cref{app:rules} states every rule exactly and proves that none
of them discards a partition.

\subsection{Full classes and profiles}\label{sec:overview-profiles}

Each class of a $k$-split has at most $M$ elements, so the amounts by which the classes fall short of
$M$ add up to the \emph{slack} $kM-n$. For $n=103$ and $k=9$ we have $M=12$ and slack $5$. We call the
classes of size $M$ \emph{full} and the others \emph{short}. The shortfalls of the short classes form a
partition of the slack, which we call the \emph{profile} of the split. For slack $5$ there are seven profiles, from
$(5)$ (one class of $7$ points and eight full classes) to $(1,1,1,1,1)$ (five classes of $11$ points and
four full classes). The search treats each profile separately, and in each it knows how many full
classes there are and the sizes of the short ones.

The full classes are rigid. A Sidon $M$-subset of $\iv n$ is a translate of an $M$-mark Golomb ruler of
length at most $n-1$, and there are few of these: for $n=103$, $36{,}110$ rulers with $79{,}808$
placements in $\iv{103}$ (\cref{tab:rulers}). They are listed by a backtracking search that places marks
from left to right and skips any mark that would repeat a difference. It uses no tabulated value of $G$.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l*{7}{r}}
\toprule
length & 85 & 90 & 91 & 92 & 93 & 94 & 95\\
rulers & 2 & 2 & 10 & 18 & 46 & 82 & 214\\
\midrule
length & 96 & 97 & 98 & 99 & 100 & 101 & 102\\
rulers & $416$ & $744$ & $1{,}518$ & $2{,}996$ & $4{,}974$ & $9{,}558$ & $15{,}530$\\
\bottomrule
\end{tabular}
\caption{The number $c_\ell$ of $12$-mark Golomb rulers of length $\ell\le102$ (both reflections
counted). There are none of length $86$--$89$. In total there are $36{,}110$ such rulers, with
$\sum_\ell c_\ell\,(103-\ell)=79{,}808$ placements in $\iv{103}$.}
\label{tab:rulers}
\end{table}

\subsection{Choosing the full classes}\label{sec:overview-tree}

The search chooses the full classes one at a time from the list of Sidon $M$-subsets of $\iv n$, each
disjoint from those already chosen. A partition does not order its classes, so to meet each partition
only once the full classes are chosen in increasing order of span, with ties broken by a fixed order of
the sets. Once all full classes are chosen, what is left is a \emph{leaf}: a set of uncovered points,
which must be split into Sidon sets of the short sizes.

Most branches are cut by one observation about disjoint sets, shown in \cref{fig:spans}. Suppose $N$
more full classes are to be chosen. They are disjoint, so their minima are $N$ different points and
their maxima are $N$ different points. Their total span is the sum of their maxima minus the sum of
their minima, so it is at most the sum of the $N$ largest maxima minus the sum of the $N$ smallest
minima among the sets still available. It is also at least the sum of the $N$ shortest spans available
at $N$ different minima. If the lower bound exceeds the upper bound, the branch is cut. Since the
classes are chosen in increasing order of span, the next one has at most an $N$-th of the total span,
which limits the choices at every step.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.11cm,y=0.5cm]
\draw[->] (0,0) -- (106,0) node[right] {$\iv n$};
\foreach \x in {1,103} \draw (\x,0.15) -- (\x,-0.15) node[below] {\small $\x$};
\draw[very thick] (6,1) -- (78,1);  \fill (6,1) circle (2pt); \fill (78,1) circle (2pt);
\draw[very thick] (14,2) -- (95,2); \fill (14,2) circle (2pt); \fill (95,2) circle (2pt);
\draw[very thick] (21,3) -- (101,3);\fill (21,3) circle (2pt); \fill (101,3) circle (2pt);
\foreach \y/\l in {6/y_1,14/y_2,21/y_3} \draw[dashed,gray] (\y,0) -- (\y,3.4) node[above,black] {\small $\l$};
\foreach \z/\l in {78/z_1,95/z_2,101/z_3} \draw[dashed,gray] (\z,0) -- (\z,3.4) node[above,black] {\small $\l$};
\end{tikzpicture}
\caption{Three disjoint full classes, drawn from minimum to maximum. Their minima $y_1,y_2,y_3$ are
distinct points, and so are their maxima $z_1,z_2,z_3$, so their total span
$(z_1+z_2+z_3)-(y_1+y_2+y_3)$ is at most the sum of the three largest available maxima minus the sum of
the three smallest available minima.}
\label{fig:spans}
\end{figure}

The same idea gives the other rules. There must be at least $N$ sets available, with at least $N$
different minima and $N$ different maxima. A point that no available set covers must go into a short
class, so if there are more such points than the short classes hold, the branch is cut. Joining the
minimum of each available set to its maximum gives a bipartite graph in which the $N$ classes to be
chosen are $N$ edges with no common endpoint. If fewer than $N$ points touch every edge, the branch is
cut. In the last two or three levels the search lists the remaining full classes directly, with the
same bounds, instead of one level at a time. Finally, the reflection $x\mapsto n+1-x$ maps splits to
splits, so the search keeps only one of each pair of mirror-image first classes, which halves the work.

\subsection{Leaves}\label{sec:overview-leaves}

At a leaf of $\iv{103}$ between $7$ and $55$ points are left. The search lists the Sidon subsets of these
points of the sizes still needed and looks for a partition among them, always covering next the point
that lies in the fewest candidate sets. When every short class has at least two points, a faster
procedure picks the class of smallest span first and bounds its span by the minima and maxima of the
remaining points, as in \cref{fig:spans}. Stevens~\cite{Stevens2026} uses the same ordering argument with
weights in place of spans. For $\iv{125}$ the search also gives each point a weight that grows towards
the ends of $\iv n$: the short classes must carry a certain least weight, and leaves without enough
weight left are refuted.

\subsection{Certificates}\label{sec:overview-cert}

For the certified results the proof does not rely on the search program. The search writes a
\emph{certificate}, one record for each node of the search tree at which it stops or branches, stating
which rule cuts the node, that the leaf has no solution, or which children it has. A separate
\emph{checker} of about $1{,}000$ lines reads the certificate, computes the Sidon sets and rulers it needs
by its own search, verifies every record and decides every leaf itself. It shares no code with the
search, uses no tabulated value of $G$ and no floating point. A certificate is divided by profile and by
first full class, so its parts can be checked separately and the results merged (\cref{app:parts}).

\begin{proposition}\label[proposition]{thm:checker}
Let $1\le n\le127$ and $1\le k\le16$. If the checker accepts a certificate for $n$ and $k$, then $\iv n$
has no $k$-split.
\end{proposition}

The proof is in \cref{app:rules}. It rests on the soundness of each rule, on the checker implementing
them as stated, and on the compiler, operating system and hardware. It does not rest on the search
program, on the values of $G$, or on any table computed by another program.

\section{A heuristic count of splits}\label{sec:heuristic}

The following estimate is used in no proof. Fix $n$, sizes $s_1,\dots,s_k$ with sum $n$, and the costs
$w$ of \cref{app:cost}, and let $W=w(\iv n)$. For a size $s$ and a cost $c$ let $\varphi_s(c)$ be the proportion
of Sidon sets among the $s$-subsets of $\iv n$ of cost $c$. If, given its size and cost, a class of a
uniformly random partition of $\iv n$ into classes of sizes $s_1,\dots,s_k$ were Sidon independently
of the other classes, the expected number of $k$-splits with these class sizes would be
\[
  E(s_1,\dots,s_k)=P(s_1,\dots,s_k)\,\mathbb E\Bigl[\prod_{i=1}^k\varphi_{s_i}(C_i)\Bigr],
\]
where $P$ is the number of such partitions and $C_1,\dots,C_k$ are the costs of their classes, which
always sum to $W$. We evaluate the expectation by treating the $C_i$ as normal variables conditioned on
their sum, with the counts of Sidon sets by cost taken exactly for the largest sizes and by an unbiased
sampling count otherwise. Nothing is fitted. For $k=7$ the estimate gives $5{,}088$ splits of $\iv{64}$
with sizes $10+6\times9$ and $12.3$ of $\iv{65}$ with sizes $2\times10+5\times9$, against $5{,}942$ and $12$
found by complete searches of these two shapes. The $12$ splits of $\iv{65}$ are $6$ up to reflection.
Espinosa-Garc\'ia and Pellicer~\cite[Section~4]{EP2026} list five of them and conjecture that these five
and their reflections are all the $7$-splits of $\iv{65}$ with sizes $2\times10+5\times9$. The partition of $\iv{65}$ in \cref{tab:split65} is neither one of their five nor a reflection of one.
Its two $10$-element classes have spans $62$ and $63$, whereas each of their five partitions has a
$10$-element class of span $55$. So the conjecture is false.

\begin{table}[ht]
\centering\small
\begin{tabular}{cll}
\toprule
class & elements & size\\
\midrule
1 & $1, 5, 13, 23, 26, 28, 37, 56, 57, 63$ & 10\\
2 & $2, 20, 21, 24, 33, 44, 50, 58, 60, 65$ & 10\\
3 & $3, 4, 27, 30, 32, 39, 43, 49, 64$ & 9\\
4 & $6, 15, 16, 22, 36, 40, 48, 51, 53$ & 9\\
5 & $7, 14, 19, 25, 29, 38, 52, 54, 55$ & 9\\
6 & $8, 11, 17, 34, 41, 45, 46, 59, 61$ & 9\\
7 & $9, 10, 12, 18, 31, 35, 42, 47, 62$ & 9\\
\bottomrule
\end{tabular}
\caption{A partition of $\iv{65}$ into seven Sidon sets that is not among those listed by Espinosa-Garc\'ia
and Pellicer~\cite[Section~4]{EP2026}.}
\label{tab:split65}
\end{table}

Summed over all sizes, the estimate is larger than $1$ on the last interval that has a $k$-split and
smaller than $1$ on the first that has none, for every known value except $k=6$ (\cref{fig:heuristic}).
For $k=6$ it is one step early: it gives $86$ for $\iv{49}$ but only $0.15$ for $\iv{50}$, which has a $6$-split.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.32cm,y=0.54cm,every node/.style={font=\scriptsize},
  yes/.style={circle,draw,fill=black,inner sep=1.5pt},no/.style={circle,draw,fill=white,inner sep=1.5pt},
  guess/.style={rectangle,draw,fill=black!30,inner sep=2pt}]
\fill[black!5] (4.45,-6) rectangle (14.65,0);
\draw (4.45,-6) rectangle (14.65,6);
\fill[black!22] (12.64,4.77) -- (13.00,1.90) -- (13.36,-1.00) -- (13.36,-4.96) -- (13.00,-1.10) -- (12.64,1.72) -- cycle;
\fill[black!22] (13.64,5.00) -- (14.00,1.15) -- (14.36,-2.30) -- (14.36,-4.80) -- (14.00,-0.77) -- (13.64,3.04) -- cycle;
\draw[thick] (4.45,0) -- (14.65,0);
\draw[black!40] (11.5,-6) -- (11.5,6);
\node[above] at (8,6) {$\SR(k)$ known};
\node[above] at (13.05,6) {predicted};
\foreach \e in {-4,-2,2,4} \draw (4.45,\e) -- ++(-2pt,0) node[left] {$10^{\e}$};
\draw (4.45,0) -- ++(-2pt,0) node[left] {$1$};
\foreach \k in {5,...,14} \node[below] at (\k,-6) {$\k$};
\node[below] at (9.55,-6.75) {\small $k$};
\node[rotate=90] at (3.45,0) {\small estimated number of $k$-splits of $\iv n$};
\draw (4.84,2.61) node[yes,label=above:$35$] {} -- (5.16,-0.35) node[no,label=below:$36$] {};
\draw (5.68,1.93) node[yes,label=above:$49$] {} -- (6,-0.82) node[yes,label=right:$50$] {} -- (6.32,-4.00) node[no,label=below:$51$] {};
\draw (6.84,1.11) node[yes,label=above:$65$] {} -- (7.16,-1.70) node[no,label=below:$66$] {};
\draw (7.84,0.54) node[yes,label=above:$82$] {} -- (8.16,-2.80) node[no,label=below:$83$] {};
\draw (8.84,0.45) node[yes,label=above:$102$] {} -- (9.16,-2.23) node[no,label=below:$103$] {};
\draw (9.84,2.34) node[yes,label=above:$121$] {} -- (10.16,-1.01) node[no,label=below:$122$] {};
\draw (10.84,0.77) node[yes,label=above:$145$] {} -- (11.16,-1.82) node[no,label=below:$146$] {};
\draw (11.84,2.35) node[yes,label=above:$167$] {} -- (12.16,-0.96); \node[guess,label=below:$168$] at (12.16,-0.96) {};
\draw[dashed] (12.64,1.72) -- (12.64,4.77); \node[guess] at (12.64,1.72) {}; \node[guess] at (12.64,4.77) {};
\draw[dashed] (13.00,-1.10) -- (13.00,1.90); \node[guess] at (13.00,-1.10) {}; \node[guess] at (13.00,1.90) {};
\draw[dashed] (13.36,-4.96) -- (13.36,-1.00); \node[guess] at (13.36,-4.96) {}; \node[guess] at (13.36,-1.00) {};
\node[above=2pt] at (12.82,4.77) {$191$--$192$}; \node[below=2pt] at (13.18,-4.96) {$192$--$193$};
\draw[dashed] (13.64,3.04) -- (13.64,5.00); \node[guess] at (13.64,3.04) {}; \node[guess] at (13.64,5.00) {};
\draw[dashed] (14.00,-0.77) -- (14.00,1.15); \node[guess] at (14.00,-0.77) {}; \node[guess] at (14.00,1.15) {};
\draw[dashed] (14.36,-4.80) -- (14.36,-2.30); \node[guess] at (14.36,-4.80) {}; \node[guess] at (14.36,-2.30) {};
\node[above=2pt] at (13.82,5.00) {$217$--$218$}; \node[below=2pt] at (14.18,-4.80) {$218$--$219$};
\end{tikzpicture}
\caption{The estimated number of $k$-splits of $\iv n$, summed over all class sizes, on a logarithmic scale. The
labels are the values of $n$. Filled dots: $\iv n$ has a $k$-split. Open dots: it has none. For $k\le11$ the last two dots are
$n=\SR(k)-1$ and $n=\SR(k)$, and for $k=6$ we also show $n=49$. Gray squares: the answer is not known. For $k=13$ and $k=14$ the squares are at
$n=191,192,193$ and $n=217,218,219$. The bottom square of each dashed line leaves out the largest class size and the top one extrapolates its
share. The shaded region covers the range between them, and neither edge is a bound. Its labels are the candidates for
$\SR(k)-1$ (above) and $\SR(k)$ (below). The predictions for $k\ge12$ are guesses, not bounds.}
\label{fig:heuristic}
\end{figure}

For $k=11$ the estimate gives about $1{,}900$ splits of $\iv{144}$, $5.9$ of $\iv{145}$ and $0.015$ of
$\iv{146}$. We made it before any split of $\iv{141}$ or larger was known. It predicted $\SR(11)=146$,
which \cref{thm:eleven} confirms, and it is the reason we focused the search for $k=11$ on $\iv{145}$
and $\iv{146}$.

For $k=12$ the estimate is about $220$ for $\iv{167}$ and $0.11$ for $\iv{168}$, which suggests
$\SR(12)=168$. The partition of $\iv{\twelvesplit}$ in \cref{tab:split12} gives $\SR(12)\ge\twelvelow$. For $k=13$ and $k=14$ the largest class size is too rare to sample, so we can only
bracket its share (\cref{fig:heuristic}). That suggests $\SR(13)$ is $192$ or $193$ and $\SR(14)$ is $218$ or $219$, with
less confidence. The fit behind these ranges can be tested where the exact estimate is known. With the largest size
counted exactly it is within a factor of $1.5$ for $k=10$ and $11$, but about $80$ times too low for $k=12$,
and the extrapolated upper edge is $8$ to $40$ times too high there. Errors of this size leave the
two candidates for $\SR(13)$ and $\SR(14)$ unchanged. From $k=15$ on the estimate needs exact counts of the largest Sidon sets.
These are guesses, not bounds.

\section{Computational results}\label{sec:results}

\subsection{\texorpdfstring{$\SR(9)$}{SR(9)}}\label{sec:nine}

The computations ran on a desktop computer with a $16$-core AMD Ryzen~9 processor and on cloud
machines. All searches for $k=9$, including writing the certificates, took about \cSearchCPU\
CPU-hours. For $n=103$ and $k=9$ the search wrote a certificate of \cBytes\ bytes, in $20$ files, and
\cref{tab:103} shows it by profile. Most of the work lies in the leaves of the profiles with many short
classes: the profile $(1,1,1,1,1)$ alone has almost $3\times10^{10}$ leaves.

The checker, using \ref{it:table} for the sizes $11$ (with $L=102$) and $10$ (with $L=86$), finds
that the largest Sidon subset of $\iv{103}$ has $12$ elements, finds the $79{,}808$ Sidon $12$-subsets
counted in \cref{tab:rulers}, and builds its own tables of all $50{,}622{,}058$ $11$-mark rulers of
length at most $102$ and all $25{,}969{,}484$ $10$-mark rulers of length at most $86$. It accepts the
certificate: it decides all \cLeaves\ leaves itself, verifies every root, and finds every one of the
\cTasks\ tasks covered. The check was divided into parts, the heaviest tasks into sub-ranges of their
leaves, and the results were merged by a final run of the checker (\cref{app:parts}). It took about
\cCheckCPU\ CPU-hours.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{llrrr}
\toprule
profile & class sizes & tasks & nodes & leaves\\
\midrule
\cRows
\midrule
total       &                           & \cTasks & \cNodes & \cLeaves\\
\bottomrule
\end{tabular}
\caption{The certificate for $\iv{103}$, $k=9$, by profile. Tasks: children of the root. Nodes:
nodes of the packing tree visited by the search, not counting those inside \rec{clique} and \rec{enum}
records. Leaves: leaves of the packing tree in the certificate, each decided by the checker. Profiles
with the same number of full classes and the same $\sum_jT_j$ have the same tree (rule P4 uses only
$\sum_jT_j$), but their leaves are decided for different class sizes.}
\label{tab:103}
\end{table}

\begin{proof}[Proof of \cref{thm:main}]
The partition of $\iv{102}$ in \cref{tab:split102} and~\eqref{eq:monotone} give $\SR(9)\ge103$. The
final run of the checker accepts the certificate for $n=103$, $k=9$, together with the done records
written by the runs of the checker on the parts of the same certificate files. By \cref{thm:checker} and \cref{app:parts},
$\iv{103}$ has no $9$-split, and~\eqref{eq:monotone} gives $\SR(9)\le103$.
\end{proof}

The search program's own leaf procedure also found no $9$-split of $\iv{103}$. In addition, a
certificate for $\iv{104}$ ($44{,}494$ tasks, $16{,}197{,}203{,}200$ leaves), checked in a single run by
a version of the checker without \cref{lem:sf}, was accepted after about $340$ CPU-hours. By
\eqref{eq:monotone} this also follows from the result for $\iv{103}$.

Since the outcome of the search is negative, we tested both programs on instances with known
answers. We tested the checker against a brute-force search on certificates for $k=2,3,4$ and every
$n\le\SR(k)$, and on $36$ single profiles, $28$ of them feasible, with and without the tables of
\ref{it:table}. It accepts the certificates for $\iv{36}$, $\iv{51}$ and $\iv{66}$ ($k=5,6,7$) and
rejects those for $\iv{35}$, $\iv{50}$ and $\iv{65}$, each at a leaf that has a solution. For
$\iv{65}$ this holds with every leaf procedure and table option. For $\iv{102}$ we took the task that
contains the reflected split of \cref{tab:split102} and let the checker decide only the leaf of that
split, and it rejects the task. It also rejects all $101$ corrupted certificates that we produced, run with one and with three threads. They are of ten
kinds: a child dropped or added, a wrong vertex cover, a wrong record kind, a leaf replaced by a
pruning record, a wrong leaf count or hash, truncation, and a missing or misnumbered task. These tests
give the same answers when \cref{lem:sf} is used for every leaf with at least two classes, and when
the tables of \ref{it:table} are cut at small lengths. The search program itself reproduces
$\SR(k)$ for $k\le4$ against brute force. Finally, a second enumerator of Sidon sets, written
separately, gives the same Sidon $12$-subsets of $\iv{105}$ and the same numbers of $11$-mark rulers of
each length up to $104$ as the enumerator used by the search, and finds no $13$-element Sidon subset of
$\iv{104}$.

\subsection{\texorpdfstring{$\SR(10)$}{SR(10)}}\label{sec:ten}

For $k=10$ and $120\le n\le127$ the largest Sidon subset of $\iv n$ has $M=13$ elements, and the
slack is $130-n$. The partition of $\iv{121}$ in \cref{tab:split121} was found by the search of
\cref{sec:124} for $n=121$ and the profile with one $13$-element class, run as a search for a partition
that stops at the first one found and takes the tasks in decreasing order of an estimate of the number of
partitions they contain. The estimate sums, over the final steps of a task, the proportion of Sidon sets
among the sets of $\iv{121}$ with the size and cost of the remaining set. Each class of the partition is a
Sidon set, as one checks from the differences, and together they partition $\iv{121}$.

For $n=125$ the slack is $5$, and there are seven profiles, as for $\iv{103}$ and $k=9$. The search
wrote a certificate for $\iv{125}$, and the checker accepts it: using \ref{it:table} for the sizes
$12$ with $L=118$ and $11$ with $L=104$, it finds $305{,}430$ Sidon $13$-subsets of $\iv{125}$, builds its
own tables of all $41{,}043{,}764$ $12$-mark rulers of length at most $118$ and all $93{,}321{,}496$ $11$-mark
rulers of length at most $104$, finds the $410$ light $12$-sets of \cref{lem:floor} (with $c=140$), decides
all $652{,}940{,}835{,}567$ leaves and finds all $132{,}248$ tasks covered. The check was divided into $260$
parts and merged by one run (\cref{app:parts}). Earlier, $\iv{126}$ (slack $4$) was checked and merged in
one run in the same way, and $\iv{127}$ (slack $3$, whose $63$\,GB certificate exceeded the memory of a
single merge) was merged in two runs covering all three profiles, both without \cref{lem:floor}. These
results also follow from the one for $\iv{125}$ by~\eqref{eq:monotone}. \Cref{tab:ten} gives the sizes.

\begin{table}[ht]
\centering\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{rrrrrrrl}
\toprule
$n$ & profiles & tasks & nodes & leaves & search & check & verification\\
\midrule
$127$ & $3$ & $115{,}853$ & $4{,}763{,}383{,}803$ & $22{,}025{,}258$ & $395$ & $478$ & certificate checked\\
$126$ & $5$ & $133{,}007$ & $892{,}002{,}164$ & $96{,}932{,}650{,}751$ & $204$ & $192$ & certificate checked\\
$125$ & $7$ & $132{,}248$ & $452{,}587{,}262$ & $652{,}940{,}835{,}567$ & $482$ & $688$ & certificate checked\\
$124$ & $11$ & $135{,}983$ & $316{,}985{,}031$ & $1{,}622{,}720{,}685{,}222$ & $41$ & -- & search only\\
$123$ & $15$ & $126{,}218$ & $109{,}925{,}305$ & $148{,}944{,}559{,}209$ & $87$ & -- & search only\\
$122$ & $22$ & $117{,}029$ & $49{,}264{,}373$ & $19{,}345{,}950{,}998$ & $2{,}199$ & -- & search only\\
\bottomrule
\end{tabular}
\caption{The computations for $k=10$. Search and check: CPU-hours, counting desktop thread-hours and cloud vCPU-hours alike. For $\iv{122}$, the profile with sizes $2\times13+8\times12$ was searched by pairs of $13$-sets
(\cref{sec:124}), but its tasks, nodes and leaves are counted here in the packing tree. For $\iv{124}$, $\iv{123}$ and $\iv{122}$ the leaves are
decided by the rules of \cref{sec:124}, and no certificate was written.}
\label{tab:ten}
\end{table}

The partition of $\iv{121}$ in \cref{tab:split121} and~\eqref{eq:monotone} give $\SR(10)\ge122$. The
final run of the checker accepts the certificate for $n=125$, $k=10$, together with the done records of
the runs on its parts. By \cref{thm:checker} and \cref{app:parts}, $\iv{125}$ has no $10$-split, and~\eqref{eq:monotone} gives
$\SR(10)\le125$.

\subsection{\texorpdfstring{$\SR(10)$}{SR(10)}: searches for \texorpdfstring{$\iv{124}$}{[124]}, \texorpdfstring{$\iv{123}$}{[123]} and \texorpdfstring{$\iv{122}$}{[122]}}\label{sec:124}

For $n=124$ the slack is $6$ and there are eleven profiles. The certificate-writing search of
\cref{sec:reduction} would need, by sampling, between $10^5$ and $10^6$ CPU-hours, almost all in the
profile $(1,1,1,1,1,1)$, whose leaves ask for a partition of $72$ points into six Sidon $12$-sets. We
searched $\iv{124}$ with the packing tree of \cref{sec:reduction} and faster leaf rules, without writing a certificate.

The leaves are decided by the cost-ordered rule of Stevens~\cite[Section~3]{Stevens2026}. Each point
of $\iv n$ gets an integer cost, large near the ends and small in the middle (\cref{app:cost}). If $m$
classes of one size are still to be found among points of total cost $W$, the cheapest of them costs at
most $W/m$. So it is enough to try as the next class the Sidon sets of cost at most $W/m$, from a list
sorted by cost, and to look for the other classes only after it in the list. Points near the ends are
expensive, so few sets can come first. The rule extends to classes of two sizes, with lower bounds on
the costs of the smaller ones. When the bound passes the end of the list, the leaf goes to the
exhaustive procedure of \cref{sec:overview-leaves}. In that procedure, a smallest short class whose size
occurs only once is never chosen: it is what remains at the end. In the profile $(1,1,1,1,1,1)$ of
$\iv{124}$ the weight floor of \cref{sec:overview-leaves} is also used. The rules are stated exactly in
\cref{app:cost} and proved in Lean (\cref{sec:eight}). None of them loses a partition.

The search finds no partition of $\iv{124}$ in any of the eleven profiles (\cref{tab:ten}). It took
$41$ CPU-hours, and $27{,}010$ nodes went past the end of the list and were decided by the exhaustive
leaf procedure. The same search, without the weight floor and with the rule for smaller classes extended
to two smaller sizes (\cref{app:cost}), finds no partition of $\iv{123}$ (slack $7$, fifteen profiles).
It took $87$ CPU-hours, most of them in the profiles with class sizes $3\times13+7\times12$ and
$4\times13+5\times12+11$, and about $8\times10^6$ nodes went to the exhaustive procedure.

Since no certificate was written, these results rest on the search program. The rules themselves are
proved in Lean (\cref{sec:eight}). The following tests support the claim that the program implements
them correctly and that its lists are complete. On $\iv{82}$ with $k=8$, the cost rule, in both its plain form and the form that shares work between leaves (\cref{app:cost}), run on all
$1{,}276{,}604$ leaves of profile $(1,1,1,1,1,1)$, find exactly the six $8$-splits of that profile up to
reflection, and no others. On $\iv{64}$ with $k=7$, the rules for one and two smaller classes find
the same $9$ feasible leaves as the search's exhaustive leaf procedure. On leaves from splits of
$\iv{81}$ ($k=8$), $\iv{102}$ ($k=9$) and $\iv{120}$ ($k=10$), on several thousand leaves built around
planted partitions at $n=124$ and $900$ families at $n=118$ (finding all $6{,}262$ planted solutions),
and on $20{,}000$ real leaves each of $\iv{103}$, $\iv{125}$ and $\iv{126}$, the new rules agree with
that procedure. In addition, the hardest profile of $\iv{124}$ ($(1,1,1,1,1,1)$, $36{,}799$ tasks) was
repeated with a separately written GPU leaf step, and the profile $3\times13+7\times12$ of $\iv{123}$
($29{,}691$ tasks) with a separately written last step. Both matched the leaf count of every task and
found no partition. These repeats share the packing code and cost rule with the first runs, so they are
not independent proofs.

For $n=122$ (slack $8$, twenty-two profiles), the three profiles whose short classes have the two sizes
$12$ and $11$ use the cost rule for two sizes, with a second list of the Sidon $11$-subsets of cost at
most $330$ (\cref{app:cost}).

In the profile with sizes $2\times13+8\times12$, the search runs over disjoint pairs of $13$-sets
directly and takes each pair once up to reflection. These rules were tested as before. On $\iv{82}$ with
$k=8$ they find exactly the six $8$-splits of the profile $(1,1,1,1,1,1)$ up to reflection. On $\iv{64}$
with $k=7$ they find the same $9$ feasible leaves as the exhaustive leaf procedure. On leaves of
$\iv{122}$ built around planted partitions with classes of sizes $12$ and $11$, they find all $3{,}376$
planted solutions.

The search finds no partition of $\iv{122}$ in any of the twenty-two profiles. It took $2{,}199$
CPU-hours, $1{,}842$ of them in the profile with sizes $2\times13+8\times12$. That profile has
$66{,}556{,}267$ disjoint pairs of $13$-sets up to reflection (from $56{,}692$ Sidon $13$-subsets of
$\iv{122}$), and a separate program confirmed this count. In all, $226{,}500{,}319$ nodes went to the
exhaustive leaf procedure. This search was run once, by one program, and wrote no certificate.

\begin{proof}[Proof of \cref{thm:ten}]
The partition of $\iv{121}$ in \cref{tab:split121} and~\eqref{eq:monotone} give $\SR(10)\ge122$. The
search of this section finds no $10$-split of $\iv{122}$, and~\eqref{eq:monotone} gives
$\SR(10)\le122$.
\end{proof}

\subsection{\texorpdfstring{$\SR(11)$}{SR(11)}}\label{sec:eleven}

The previous bounds are $134\le\SR(11)\le158$~\cite{RRG2026}. We have $G(14)=127$ and $G(15)=151$, so
for $128\le n\le151$ the largest Sidon subset of $\iv n$ has $14$ elements.

\begin{proof}[Proof of the lower bound in \cref{thm:eleven}]
\Cref{tab:split145} in \cref{app:partitions} is an $11$-split of $\iv{145}$, and~\eqref{eq:monotone}
gives $\SR(11)\ge146$.
\end{proof}

The partition was found by a separate program that chooses the classes of the largest size in order
of cost and tries first the subproblems with the largest estimated number of splits
(\cref{sec:heuristic}). Splits of $\iv{141}$ to $\iv{144}$ were found in the same way. The partition is
easily checked by hand, and the Lean kernel checks it as well (\cref{sec:eight}).

For the upper bound we search $\iv{146}$. Eleven classes of at most $14$ points hold $154$ points, so the
slack is $8$ and there are $22$ profiles. No eight Sidon $14$-subsets of $\iv{146}$ are pairwise
disjoint, so the ten profiles with eight or more full classes have no leaves. The five profiles with
seven full classes have $14{,}870$ leaves each, and the exhaustive leaf procedure decides them. The
other seven profiles, with three to six full classes, use the cost rule of \cref{sec:124}, with the
costs rescaled to $\iv{146}$ and lists of the cheap Sidon sets of each smaller size.

Two changes make this search feasible. First, the cost rule now handles any mix of class sizes. At each
step it picks, for each size, how far down its list to look, and it branches on the listed sets up to
those points. This is enough as long as the classes beyond those points would cost more, together, than
the points that are left. Second, when few points and few classes are left, a direct search takes over
from the lists. Both rules are stated in \cref{app:cost} and proved in Lean (\cref{sec:eight}).

The search finds no $11$-split of $\iv{146}$. It took $2{,}943$ CPU-hours, $54\%$ of them in the profile
with sizes $3\times14+8\times13$. In every profile, a separate program counted the families of disjoint
$14$-sets that the search had to visit ($4{,}361{,}410{,}543{,}782$ in all), and the counts agree. Before
the run, the rule for any mix of sizes agreed with the exhaustive leaf procedure on $17{,}700$ small
leaves. Given the leaves of the known splits of $\iv{145}$, the search found them again with three to
seven classes left, and on $\iv{141}$ to $\iv{144}$ with up to four. In the profile
$3\times14+8\times13$, separately written programs decided again $1{,}105$ random leaves, all
$8{,}443$ leaves with four to six cheap $14$-sets, where about $77\%$ of the expected splits would lie,
and $1{,}156{,}647$ leaves in $69$ groups. None has a split. This search was run once, by one program
family, and wrote no certificate. An earlier search, which took minutes, had shown that $\iv{156}$ has no
$11$-split.

\begin{proof}[Proof of the upper bound in \cref{thm:eleven}]
The search of this section finds no $11$-split of $\iv{146}$, and~\eqref{eq:monotone} gives
$\SR(11)\le146$.
\end{proof}

\paragraph{Open questions.} The upper bounds $\SR(10)\le122$ and $\SR(11)\le146$ each rest on one run of
one program. A certificate that an independent checker can read, or a second search written separately,
would put them on the same footing as $\SR(9)=103$. For twelve classes the known bounds are
$155\le\SR(12)\le185$~\cite{RRG2026}. The partition of $\iv{\twelvesplit}$ in \cref{tab:split12}, found in
the same way as that of $\iv{145}$ and checked by the Lean kernel, gives $\SR(12)\ge\twelvelow$. The
estimate of \cref{sec:heuristic} suggests $\SR(12)=168$, which would follow if $\iv{168}$ has no split.
The searches get harder as $n$ comes down towards $\SR(k)$, so excluding the first interval without a
split is always the most expensive step.

\subsection{Formal verification}\label{sec:eight}

Parts of the proof are also checked in Lean~4, using the core library only, with no \texttt{sorry} and
only the standard axioms~\cite{Code}. The development defines $k$-splits as in \cref{sec:intro} and
implements the basic checking procedure of \cref{sec:cert} as a Lean function that reads the same
certificates. It uses the rules of \cref{sec:prunes,sec:reflection} and decides leaves by plain
exhaustive search. We prove that if this function accepts a certificate, then $\iv n$ has no $k$-split.
The faster parts of the C\texttt{++} checker are not in this function: the procedures of
\cref{lem:filter,lem:floor,lem:sf}, the ruler tables \ref{it:table}, the shortcut for \rec{P2} records,
the extra ruler-search bounds for ten classes and checking in parts. The Lean function also accepts only
$n\le126$.

The Lean kernel runs this function on the certificates for $\iv8$ with $k=2$ and $\iv{15}$ with $k=3$,
so these two cases are checked end to end. It also checks the partitions of $\iv{121}$, $\iv{145}$ and $\iv{\twelvesplit}$
in \cref{tab:split121,tab:split145,tab:split12}, so the lower bounds $\SR(10)\ge122$, $\SR(11)\ge146$ and
$\SR(12)\ge\twelvelow$ are kernel-checked. The certificates for $\iv{103}$ and $\iv{125}$ are far out of reach for the kernel. The
$3\times10^{10}$ leaves of the first alone would take around $10^7$ CPU-hours. A compiled run of the
verified function would take a few thousand CPU-hours, but it would trust the Lean compiler. Finding a
certificate small enough for the kernel is an open problem.

The rules used by the searches of \cref{sec:124,sec:eleven}, which write no certificate, are proved separately in
the same development, for every $n$. These are the endpoint filter of \cref{lem:filter} and the
lookahead for ten classes that follows it, the weight floor of \cref{lem:floor} with its leaf test, the
procedure of \cref{lem:sf} (in both directions), the cost rule of \cref{app:cost} for one size, for two
sizes and for any mix of sizes, the direct search for small remainders, and the two span bounds for the
held-back smallest class. Each proof assumes that the lists
of candidate sets are complete up to their caps. The proofs say nothing about the programs that
implement the rules or about the completeness of their lists, and no search is replayed in Lean.

\subsection*{Data availability}
The certificates for $\iv{103}$ and $\iv{125}$, the checker's verdicts, the exact sources of the
programs that wrote and checked them, and the logs of the searches for $\iv{103}$, $\iv{104}$,
$\iv{122}$ to $\iv{125}$, $\iv{146}$ and $\iv{156}$ are archived at~\cite{Data}. The source code of the searches, the
checker, the partitions and the Lean development are at~\cite{Code}, together with the commands that check
the archived certificates. The other certificates mentioned in this paper are not archived, since their
results follow from these two by~\eqref{eq:monotone}.

\subsection*{Use of AI tools}
AI coding agents (Anthropic's Claude and Google's Gemini) helped, under the author's direction, to
write the code, run the computations and draft this manuscript. The author reviewed and edited the
content and takes full responsibility for it. \Cref{thm:main} and the bound $\SR(10)\le125$ do not depend on trusting these agents: they rest on
the lemmas proved here and on the checker of \cref{sec:cert}. The upper bound of \cref{thm:ten} rests in
addition on the search program. The rule of \cref{sec:124} that holds back the smallest class was
proposed by Gemini. The checker was
also written with AI assistance, which is why it is kept short, shares no code with the search, and
was tested against corrupted certificates.

\subsection*{Acknowledgements}
We thank E.~Rold\'an-Pensado, M.~Raggi and T.~Garibay for publishing their verification code. Our
search follows their method, and our lower bound for $k=9$ is their partition of~$\iv{102}$. We thank
S.~Stevens, whose proof that $\SR(8)=83$ contains the ordering arguments of \cref{lem:sf} and of the cost rule in \cref{sec:124}.

\appendix

\section{Partitions}\label[appendix]{app:partitions}

\Cref{tab:split102,tab:split121,tab:split145,tab:split12} list the partitions behind the lower bounds.
Each class is a Sidon set, as one checks by listing its positive differences, and together the classes of
each table partition $\iv n$.

The $9$-split of $\iv{102}$ in \cref{tab:split102} gives $\SR(9)\ge103$. It is the partition of Rold\'an-Pensado, Raggi and
Garibay~\cite{RRG2026}, as published in their verification repository, with classes of sizes
$12,12,12,12,11,11,11,11,10$. The other three partitions are new. The $10$-split of $\iv{121}$ gives
$\SR(10)\ge122$, with sizes $13,12,12,12,12,12,12,12,12,12$. The $11$-split of $\iv{145}$ gives
$\SR(11)\ge146$, with sizes $14,14,14,14,13,13,13,13,13,12,12$. The $12$-split of $\iv{\twelvesplit}$
gives $\SR(12)\ge\twelvelow$, with sizes $15,14,14,14,14,14,14,14,14,14,13,13$. These three are checked
by the Lean kernel (\cref{sec:eight}).

\begin{table}[ht]
\centering\small
\begin{tabular}{cll}
\toprule
class & elements & size\\
\midrule
1 & $1, 4, 18, 20, 26, 38, 47, 73, 77, 78, 88, 101$ & 12\\
2 & $2, 5, 25, 29, 30, 37, 43, 59, 74, 76, 85, 95$ & 12\\
3 & $8, 15, 21, 31, 36, 60, 61, 63, 72, 80, 94, 98$ & 12\\
4 & $11, 13, 17, 35, 40, 51, 54, 66, 79, 86, 87, 96$ & 12\\
5 & $3, 9, 24, 53, 57, 64, 65, 67, 84, 89, 102$ & 11\\
6 & $6, 27, 32, 34, 42, 45, 46, 69, 75, 91, 100$ & 11\\
7 & $7, 12, 16, 33, 52, 55, 62, 68, 70, 82, 93$ & 11\\
8 & $10, 14, 19, 39, 49, 50, 56, 71, 83, 97, 99$ & 11\\
9 & $22, 23, 28, 41, 44, 48, 58, 81, 90, 92$ & 10\\
\bottomrule
\end{tabular}
\caption{A partition of $\iv{102}$ into nine Sidon sets, due to Rold\'an-Pensado, Raggi and Garibay~\cite{RRG2026}, as published in their verification code. It gives $\SR(9)\ge103$.}
\label{tab:split102}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{cll}
\toprule
class & elements & size\\
\midrule
1 & $1, 4, 12, 39, 41, 48, 63, 73, 89, 93, 94, 106, 112$ & 13\\
2 & $2, 8, 30, 44, 54, 61, 69, 70, 81, 99, 102, 104$ & 12\\
3 & $3, 6, 21, 35, 47, 51, 60, 87, 97, 98, 118, 120$ & 12\\
4 & $5, 32, 36, 38, 52, 53, 77, 82, 95, 105, 114, 117$ & 12\\
5 & $7, 13, 23, 24, 26, 50, 58, 65, 79, 83, 88, 119$ & 12\\
6 & $9, 27, 28, 33, 43, 55, 64, 66, 96, 109, 113, 116$ & 12\\
7 & $10, 20, 29, 31, 46, 62, 68, 75, 76, 80, 100, 103$ & 12\\
8 & $11, 19, 37, 42, 57, 67, 74, 86, 107, 108, 110, 121$ & 12\\
9 & $14, 15, 17, 25, 34, 49, 72, 78, 85, 90, 111, 115$ & 12\\
10 & $16, 18, 22, 40, 45, 56, 59, 71, 84, 91, 92, 101$ & 12\\
\bottomrule
\end{tabular}
\caption{A new partition of $\iv{121}$ into ten Sidon sets. It gives $\SR(10)\ge122$.}
\label{tab:split121}
\end{table}

\begin{table}[ht]
\centering\small
\begin{tabular}{cll}
\toprule
class & elements & size\\
\midrule
1 & $3, 17, 37, 44, 56, 59, 60, 69, 77, 105, 107, 131, 136, 142$ & 14\\
2 & $4, 16, 25, 31, 36, 50, 78, 80, 81, 88, 104, 117, 121, 139$ & 14\\
3 & $6, 24, 28, 41, 57, 64, 65, 67, 95, 109, 114, 120, 129, 141$ & 14\\
4 & $7, 15, 34, 35, 39, 45, 76, 79, 92, 94, 101, 115, 127, 144$ & 14\\
5 & $1, 5, 20, 21, 53, 66, 84, 87, 89, 96, 113, 124, 138$ & 13\\
6 & $2, 14, 40, 48, 51, 83, 98, 102, 103, 112, 119, 125, 143$ & 13\\
7 & $9, 10, 22, 38, 61, 63, 71, 93, 97, 108, 111, 128, 135$ & 13\\
8 & $11, 18, 23, 26, 47, 49, 86, 90, 99, 100, 118, 134, 145$ & 13\\
9 & $13, 27, 30, 43, 52, 62, 70, 85, 106, 126, 130, 132, 137$ & 13\\
10 & $8, 19, 32, 42, 46, 54, 72, 75, 91, 116, 122, 123$ & 12\\
11 & $12, 29, 33, 55, 58, 68, 73, 74, 82, 110, 133, 140$ & 12\\
\bottomrule
\end{tabular}
\caption{A new partition of $\iv{145}$ into eleven Sidon sets. It gives $\SR(11)\ge146$.}
\label{tab:split145}
\end{table}

\begin{table}[ht]
\centering\footnotesize
\begin{tabular}{cll}
\toprule
class & elements & size\\
\midrule
1 & $1, 5, 25, 31, 39, 66, 87, 102, 103, 105, 112, 134, 145, 157, 162$ & 15\\
2 & $2, 29, 41, 44, 48, 50, 64, 88, 93, 101, 118, 119, 129, 151$ & 14\\
3 & $4, 12, 13, 38, 61, 65, 75, 77, 80, 97, 108, 115, 121, 166$ & 14\\
4 & $7, 8, 10, 16, 53, 72, 84, 94, 107, 114, 132, 143, 147, 164$ & 14\\
5 & $9, 14, 18, 32, 45, 83, 98, 99, 109, 133, 139, 141, 158, 161$ & 14\\
6 & $11, 15, 23, 24, 56, 58, 76, 79, 86, 125, 130, 136, 152, 167$ & 14\\
7 & $17, 34, 46, 60, 67, 69, 82, 85, 116, 122, 126, 127, 146, 154$ & 14\\
8 & $19, 22, 30, 37, 51, 73, 74, 90, 100, 131, 135, 140, 159, 165$ & 14\\
9 & $20, 35, 47, 54, 55, 57, 78, 95, 106, 111, 120, 124, 150, 156$ & 14\\
10 & $21, 26, 49, 59, 62, 70, 71, 89, 96, 113, 128, 142, 144, 148$ & 14\\
11 & $3, 6, 27, 28, 36, 43, 63, 91, 104, 110, 149, 153, 163$ & 13\\
12 & $33, 40, 42, 52, 68, 81, 92, 117, 123, 137, 138, 155, 160$ & 13\\
\bottomrule
\end{tabular}
\caption{A new partition of $\iv{\twelvesplit}$ into twelve Sidon sets. It gives $\SR(12)\ge\twelvelow$.}
\label{tab:split12}
\end{table}

\section{The search in detail}\label[appendix]{app:rules}

This appendix states the rules of \cref{sec:reduction} and proves that none of them discards a split.
Fix a profile with short sizes $T_1,\dots,T_d$, so that there are $k-d$ full classes of size $M$, and let
$\tau$ be the multiset of the nonzero $T_j$.

Order the list $\Full$ of all Sidon $M$-subsets of $\iv n$ by span, breaking ties by
$\mask(A)=\sum_{x\in A}2^x$, and write $A\prec B$ if $A$ comes first. A node of the search tree is a
$\prec$-increasing sequence of disjoint sets from $\Full$. It leaves $N$ full classes to choose, the
uncovered set $U$, and the \emph{live list} $\mathcal Q$ of the sets of $\Full$ that come after the
chosen ones and avoid them. Its children add one set of $\mathcal Q$, and a node with $N=0$ is a
\emph{leaf}. A \emph{completion} of a node is a choice of $N$ disjoint sets $A_1\prec\dots\prec A_N$
from $\mathcal Q$ together with a split of the rest of $U$ into Sidon sets with sizes $\tau$. Every
$k$-split with this profile is a completion of the root, and if a node has a completion, so does its
child that adds $A_1$. A rule is \emph{sound} if it never removes a node that has a completion.

Almost every rule below comes from three simple facts. Disjoint sets have different minima and different
maxima. The shortest of several sets is no longer than their average. Each point lies in exactly one
class.

\subsection{Listing rulers}\label[subappendix]{sec:rulers}

To list the $m$-mark Golomb rulers of length at most $L$, place marks from left to right, starting at
$0$. Let $D$ be the set of differences used so far. A new mark $x$ above the last one must not repeat a
difference in $D$. If $r$ marks are still to come after $x$, the $r$ gaps between them are distinct
positive integers outside $D$, so they need at least the sum of the $r$ smallest such integers. The
search stops trying larger $x$ once that sum added to $x$ exceeds $L$, and it skips $x$ if the test
fails after the differences of $x$ are added to $D$. Every ruler passes both tests at every mark, so each
is listed exactly once.

For ten classes the checker first computes $G(1),\dots,G(M)$ with this search and then uses two
shortcuts. The mark $x$ and the $r$ marks after it form an $(r+1)$-mark ruler, so $x+G(r+1)\le L$. And it
looks for only one ruler of each mirror pair. For $m\ge3$ marks, the middle of a ruler (its middle mark,
or the point halfway between its two middle marks) is never exactly at half its length, since that would
repeat a difference. So exactly one of a ruler and its mirror image has its middle in the left half. The
checker lists those, using the same bounds up to the middle, and adds their mirror images.

\subsection{Pruning and the last levels}\label[subappendix]{sec:prunes}

Let $\mathcal Q$ be a list of sets. For each point that is the minimum of a set in $\mathcal Q$, take the
least span of such a set. The sum of the $r$ smallest of these values is $\lambda_r(\mathcal Q)$.
Define $\lambda^+_r(\mathcal Q)$ in the same way with maxima.

\begin{lemma}[disjoint endpoints]\label[lemma]{lem:filter}
Let $A_1,\dots,A_r$ be disjoint nonempty finite sets of integers whose minima lie in a set $Y$ and whose
maxima lie in a set $Z$. Then $Y$ and $Z$ have at least $r$ elements. Let $y_1<\dots<y_r$ be the $r$
smallest elements of $Y$ and $z_1<\dots<z_r$ the $r$ largest of $Z$, and put
\[
  \beta_r(Y,Z)=\sum_{i=1}^r(z_i-y_i),\qquad \delta_r(Y,Z)=\min_{1\le i\le r}(z_i-y_i).
\]
\begin{enumerate}[label=(\alph*),nosep]
\item The total span of $A_1,\dots,A_r$ is at most $\beta_r(Y,Z)$.
\item For each $i$, some $A_j$ lies inside $[y_i,z_i]$. In particular the shortest $A_j$ has span at
most $\delta_r(Y,Z)$.
\item If all $A_j$ belong to a list $\mathcal Q$, their total span is at least $\lambda_r(\mathcal Q)$
and at least $\lambda^+_r(\mathcal Q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The $r$ minima are different elements of $Y$ and the $r$ maxima are different elements of $Z$. The total
span is the sum of the maxima minus the sum of the minima, which gives (a). Each $A_j$ is at least as
long as the shortest set of $\mathcal Q$ with the same minimum, which gives (c). For (b), number the
sets by increasing minimum. Then $A_i,\dots,A_r$ all have minimum at least $y_i$. They have $r-i+1$
different maxima, and only $r-i$ elements of $Z$ are larger than $z_i$, so one of them ends at $z_i$ or
before.
\end{proof}

We write $\beta_r(\mathcal Q)$ and $\delta_r(\mathcal Q)$ when $Y$ and $Z$ are the minima and maxima of
the sets in $\mathcal Q$, and $\beta_r(R)$ and $\delta_r(R)$ when $Y=Z=R$.

At a node with $N\ge1$, the search may remove the node if
\begin{description}[leftmargin=2.2em,style=nextline,nosep]
\item[P1] $\mathcal Q$ has fewer than $N$ sets,
\item[P2] $\mathcal Q$ has fewer than $N$ different minima or fewer than $N$ different maxima,
\item[P3] $\lambda_N(\mathcal Q)>\beta_N(\mathcal Q)$,
\item[P4] more than $\sum_jT_j$ points of $U$ lie in no set of $\mathcal Q$, or
\item[P5] the graph with an edge from $\min A$ to $\max A$ for each $A\in\mathcal Q$ has a vertex
cover with fewer than $N$ vertices.
\end{description}
When it branches, it keeps only the children $A$ with $N\spn A\le\beta_N(\mathcal Q)$ (the \emph{child
rule}). All of this is sound. The future full classes $A_1\prec\dots\prec A_N$ of a completion are $N$
disjoint sets of $\mathcal Q$, so P1--P3 fail by \cref{lem:filter}. Their edges share no endpoint, so a
vertex cover needs $N$ vertices. A point that lies in no set of $\mathcal Q$ must be in a short class,
and the short classes hold $\sum_jT_j$ points. Finally $A_1$ is the shortest of the $A_j$, so
$N\spn A_1\le\beta_N(\mathcal Q)$.

\paragraph{The last levels.} At a \rec{clique} or \rec{enum} record the checker reads no further records.
It lists the leaves below the node itself, by choosing the last $N$ full classes from $\mathcal Q$ in
order, under a budget $b$ for their total span. For \rec{clique} the budget is $\beta_N(\mathcal Q)$,
and for \rec{enum} there is none.

Suppose $r$ classes are still to be chosen. The next one is the shortest of them, so its span $s$ is at
most $b/r$. The other $r-1$ classes then have total span at most $b-s$, and each is at least as long as
$s$, so each has span at most $b-(r-1)s$. The checker drops every set that breaks these bounds, meets a
chosen class, or comes before it in the order. For $r\ge3$ it also applies P2 and P3 to the sets that are
left and lowers $b$ to their $\beta_r$. By \cref{lem:filter} the classes of a completion are never
dropped, so every leaf that has a split is listed. For \rec{clique} it also drops at the start every set
whose span, plus $N-1$ times the least span in $\mathcal Q$, exceeds $b$. This is sound for the same
reason.

\paragraph{Endpoint filter.} For ten classes the checker uses \cref{lem:filter} more fully. With $r\ge2$
classes still to choose, it repeats the following until nothing changes. It lowers $b$ to
$\beta_r(\mathcal Q)$ if that is smaller. It stops if $\lambda_r(\mathcal Q)$ or $\lambda^+_r(\mathcal Q)$
exceeds $b$, or if the shortest set in $\mathcal Q$ is longer than $b/r$ or than $\delta_r(\mathcal Q)$.
And it drops a set $C$ if fewer than $r-1$ minima or maxima of $\mathcal Q$ lie outside $C$, or if the
span of $C$ exceeds $b$ minus the larger of $\lambda_{r-1}(\mathcal Q)$ and $\lambda^+_{r-1}(\mathcal Q)$.
Each test is \cref{lem:filter}, applied to the $r$ classes of a completion, or to the $r-1$ classes other
than $C$.

Before it goes on with a chosen class $C$, the checker also looks one step ahead, at the minima and
maxima outside $C$ of the sets after $C$. The other $r-1$ classes are at least as long as $C$. So it
skips $C$ unless there are at least $r-1$ of each, $\beta_{r-1}\ge(r-1)\spn C$ and
$\delta_{r-1}\ge\spn C$, and it lowers the budget to $\beta_{r-1}$ if that is smaller. Again this is
\cref{lem:filter}, for these $r-1$ classes.

\paragraph{Weight floor.} For $\iv{125}$, in the profiles where all $d\ge1$ short classes have size
$t=M-1$, give $x\in\iv n$ the weight $w'(x)=\max(45-x,\,0,\,x-(n-44))$. It is zero in the middle and
grows towards both ends. Call a Sidon $t$-set \emph{light} if its weight is less than a fixed $c$. Put
$F(U,0)=0$. For $d\ge1$, put $F(U,d)=cd$ if $U$ contains no light set. Otherwise let $X$ be a lightest
light set in $U$, let $p$ be a fixed point of $X$, and put $F(U,d)=w'(X)+F(U\setminus\{p\},d-1)$.

\begin{lemma}[weight floor]\label[lemma]{lem:floor}
Any $d$ disjoint Sidon $t$-sets inside $U$ weigh at least $F(U,d)$ together.
\end{lemma}

\begin{proof}
Induction on $d$. If $U$ contains no light set, each of the $d$ sets weighs at least $c$. Otherwise at
most one of them contains $p$. Set that one aside, or any one if none contains $p$. It weighs at least
$w'(X)$, and the other $d-1$ lie in $U\setminus\{p\}$.
\end{proof}

At a \rec{clique} or \rec{enum} record with uncovered set $U$, the checker keeps only the leaves whose
chosen full classes weigh at most $w'(U)-F(U,d)$, and it refutes every leaf $R$ with $w'(R)<F(R,d)$.
Both steps are sound by \cref{lem:floor}.

\subsection{Reflection}\label[subappendix]{sec:reflection}

The map $\refl(x)=n+1-x$ keeps Sidon sets, sizes and spans, so it maps $k$-splits to $k$-splits with the
same profile. At the root, the \emph{reflection rule} keeps a child $A$ only if
$\mask(A)\le\mask(\refl(A))$. Take a split $P$ with a full class. Among the shortest full classes of $P$
and of $\refl(P)$, let $A$ be the one with the least $\mask$. Its mirror image is one of the others, so
$\mask(A)\le\mask(\refl(A))$, and $A$ is the first full class of $P$ or of $\refl(P)$. The rule acts only
at the root, and every other rule keeps nodes with a completion, so one of $P$ and $\refl(P)$ survives
all the rules.

\subsection{Leaves}\label[subappendix]{sec:leaves}

At a leaf the checker decides whether a set $R$ splits into Sidon sets with sizes $\tau$. It must never
answer no when a split exists. To list the Sidon $t$-subsets of $R$ with least element $q$, it uses
\begin{enumerate}[label=(L\arabic*),nosep]
\item\label{it:search} the search of \cref{sec:rulers}, placing points of $R$ from $q$ upwards (with the
bound $x+G(r+1)\le L$ for ten classes), or
\item\label{it:table} a table ($t\ge4$) of all $t$-mark rulers of length at most $L$, grouped by length,
second mark and second-to-last mark. It keeps the rulers that fit inside $R-q$. This is used only when no
longer set is needed.
\end{enumerate}
The basic procedure answers no if $|R|$ is not the sum of $\tau$, and tests whether $R$ is Sidon if
$\tau$ has one element. If there are at most three classes and some size occurs once, it tries every
choice of the other classes from the lists and tests whether the rest is Sidon. Otherwise it picks a point
of $R$ that lies in the fewest listed sets, tries each of them, and recurses on the rest. Every point lies
in a class of any split, so no split is missed.

When every size in $\tau$ is at least $2$, the checker may instead choose the classes in the order of
\cref{app:rules}: by span, ties by $\mask$. With $m\ge2$ classes left, it tries each Sidon set
$X\subseteq R$ with $|X|\in\tau$ that comes after the class chosen before it and whose span $b$ satisfies
\[
  b\le\delta_m(R),\qquad mb\le\beta_m(R),\qquad b\le\delta_{m-1}(R\setminus X),
\]
and recurses on $R\setminus X$ with $\tau\setminus\{|X|\}$. With one class left it tests whether $R$ is
Sidon.

\begin{lemma}[shortest first]\label[lemma]{lem:sf}
If $R$ splits into Sidon sets with sizes $\tau$, all at least $2$, this procedure answers yes.
\end{lemma}

\begin{proof}
Let $X$ be the first class of the split in this order, and $b$ its span. Every class has span at least
$b$. \Cref{lem:filter} with $Y=Z=R$ gives $mb\le\beta_m(R)$ and $b\le\delta_m(R)$, and applied to the
other classes inside $R\setminus X$ it gives $b\le\delta_{m-1}(R\setminus X)$. So $X$ is tried, and
induction on $m$ finishes the proof.
\end{proof}

For nine classes this procedure replaces the exact cover when $|\tau|\ge4$. For ten classes it is used
whenever $|\tau|\ge2$. In both cases every size must be at least $2$. Choosing the cheapest class first
under a bound on the total cost is the argument that Stevens~\cite{Stevens2026} uses for the ten-mark
classes in his proof of $\SR(8)=83$, with integer weights as costs. Here the cost of a class is its span.

\subsection{Certificates and the checker}\label[subappendix]{sec:cert}

A certificate has a \emph{root part} for each profile and a \emph{task part} for each child of the root
that the checker keeps (a \emph{task}). Each part lists the records of its nodes in depth-first order
(\cref{tab:records}). The search finds a small vertex cover for \rec{P5} from a maximum matching, and the
checker only checks that the cover is one. Which nodes the search closes with \rec{clique} or \rec{enum}
does not matter for soundness.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.76\textwidth}@{}}
\toprule
record & what the checker verifies\\
\midrule
\rec{leaf} & $N=0$, and the leaf procedure (with \cref{lem:floor} where it applies) answers no.\\
\rec{P1}--\rec{P4} & $N\ge1$, and the rule holds for $\mathcal Q$ and $U$, which the checker computes.\\
\rec{P5} $W$ & $N\ge1$, and $W$ is a vertex cover with fewer than $N$ vertices.\\
\rec{clique} & not the root, $N\ge1$, P2 fails, and the listing of the last levels with
$b=\beta_N(\mathcal Q)$ (and \cref{lem:floor} where it applies) refutes every leaf.\\
\rec{enum} & the same as \rec{clique}, with no budget and no P2 test.\\
\rec{branch} & $N\ge1$, P2 fails, and the records of the kept children (child rule, and reflection at
the root) follow in order and are verified.\\
\bottomrule
\end{tabular}
\caption{The kinds of record in a certificate. \rec{clique} and \rec{enum} records also store a leaf count
and a hash, which the checker compares but does not rely on.}
\label{tab:records}
\end{table}

The checker is a C\texttt{++17} program that shares no code with the search and uses no floating point.
It rejects $n>127$ and $k>16$, and its source is part of~\cite{Code}. It reads from the certificate only
$n$, $k$, the reflection flag and the threshold $c$ if one is used. It computes $M$ (and
$G(1),\dots,G(M)$ for ten classes), $\Full$, the profiles, the ruler tables and the light sets itself. If
$kM<n$ it accepts at once. Otherwise it verifies the root record of every profile, and for a \rec{branch}
record at the root it requires one verified task part for each kept child. For ten classes it may accept
a \rec{P2} record for a child without building the child's live list, when the sets after the child have
fewer than $N-1$ minima or maxima outside it.

\begin{proof}[Proof of \cref{thm:checker}]
If $kM<n$ there is no $k$-split. Otherwise we show by induction on the records that the checker accepts
no record of a node with a completion, except a \rec{branch} record at a root. Take a completion
$A_1\prec\dots\prec A_N$. Rules P1--P5 and the \rec{P2} shortcut fail at the node. A \rec{leaf},
\rec{clique} or \rec{enum} record would reach the leaf $U\setminus(A_1\cup\dots\cup A_N)$, which has a
split, so by \cref{lem:filter,lem:floor,lem:sf} it is neither skipped nor refuted. So the record is
\rec{branch}. The child rule keeps $A_1$, and that child has a completion and was accepted, which
contradicts the induction.

Now suppose $\iv n$ has a $k$-split $P$. The root of its profile has a completion, so its record is
\rec{branch}, and $P$ has a full class. By \cref{sec:reflection}, one of $P$ and $\refl(P)$ has a first
full class $A$ that passes the reflection rule and the child rule. Then $A$ is a task with a completion
whose task part was accepted, a contradiction.
\end{proof}

\subsection{Checking in parts}\label[subappendix]{app:parts}

The certificates of $\iv{103}$ and $\iv{125}$ to $\iv{127}$ were checked in several runs. Everything the
checker computes at the root, the light sets and the order of the leaves depend only on $n$, $k$, the
reflection flag, $c$ and the bytes of the certificate. A \emph{part run} makes all the root checks of
\cref{sec:cert} and verifies some of the tasks, chosen by task and profile number modulo $m$. For each
task it verifies, it writes a \emph{done record} with the profile, the task number, the length of the task
part and its SHA-256 hash.\footnote{The earlier whole-task runs for $\iv{103}$ recorded the length and a
$64$-bit FNV-1a hash instead. The final run accepts that format and checks the task header itself. All
divided runs for $\iv{103}$ and all runs for $\iv{125}$ to $\iv{127}$ use SHA-256.} A heavy task can also
be divided by its leaves. A \emph{divided run} makes every check on the task part, but decides only the
leaves whose number in visit order is in one residue class modulo $m$. It records the residue and $m$.

A final run reads the certificate and the done records and repeats all the root checks. It checks each
task part itself or matches it with done records of the same profile, task number, length and hash. It
rejects duplicate task parts, done records that match nothing or disagree, a mix of whole and divided
records for one task, and divided records that do not cover each residue modulo one $m$ exactly once.
Then it checks that every task has a part, as in \cref{sec:cert}.

Assume that every done record was written by a run with the same $n$, $k$, reflection flag and $c$, and
that no two different task parts have the same hash. Then every task that the final run did not check
itself was checked on the same bytes, either whole or by $m$ divided runs that together decided every
leaf exactly once. So acceptance by the final run means the same as acceptance by a single run, and
\cref{thm:checker} applies.

\section{The cost rule in detail}\label[appendix]{app:cost}

This appendix states the leaf rules of \cref{sec:124,sec:eleven}. Any leaf they do not refute goes to the
shortest-first procedure of \cref{lem:sf}, and to the exact cover if that takes too long.

\paragraph{Costs.} Following Stevens~\cite[Section~3]{Stevens2026}, give $x\in\iv n$ the cost
$w(x)=u_{j(x)}$, where
\[
  j(x)=\Bigl\lfloor\frac{40\min(x-1,\,n-x)}{\lfloor(n-1)/2\rfloor}+\frac12\Bigr\rfloor
\]
and $u_0,\dots,u_{40}$ are
\begin{center}\small
100, 97, 92, 89, 84, 80, 75, 72, 68, 64, 60, 57, 54, 52, 48, 45, 42, 39, 37, 34, 31,\\
29, 27, 25, 24, 22, 19, 17, 16, 14, 12, 10, 8, 7, 5, 4, 3, 3, 2, 1, 0.
\end{center}
The cost $w(S)$ of a set is the sum of the costs of its points, and sets are ordered by cost, ties by
$\mask$. For the main short size $t$, the list $\mathcal K$ holds all Sidon $t$-subsets of $\iv n$ of cost
at most $K$, where $K=460$ for $n=124$ and $K=510$ for $n=123$ and $122$. It is built from the tables
\ref{it:table} and a separate search for longer sets.

\paragraph{One size.} To split $R$ into $m$ Sidon $t$-sets, test $R$ directly if $m=1$. Otherwise the
$m$ classes have integer costs that add up to $w(R)$, so the cheapest costs at most
$\lfloor w(R)/m\rfloor$. If that bound exceeds $K$, the leaf goes to the shortest-first procedure.
Otherwise the rule tries each set $X\in\mathcal K$ inside $R$ that comes after the class chosen before it
and costs at most the bound, and recurses on $R\setminus X$ with $m-1$ classes. Leaves that share all but
their last two full classes share the work of filtering $\mathcal K$ to their uncovered points. This
changes no answer.

\paragraph{Two sizes.} When there are also smaller classes of size $r$, the rule first subtracts a proved
lower bound on their total cost from $w(R)$. Once only classes of size $r$ remain, it tests one directly
and sends two or more to the shortest-first procedure. For the three profiles of $\iv{122}$ with short
sizes $12$ and $11$ there is also a list $\mathcal K'$ of all Sidon $11$-sets of cost at most $K'=330$.
The rule keeps lower bounds $\ell_{12}$ and $\ell_{11}$ on the cost of the remaining classes of each size,
since every later class costs at least as much as the one just chosen. With $a\ge1$ classes of size $12$
and $b\ge1$ of size $11$ left, it refutes $R$ if $a\ell_{12}+b\ell_{11}>w(R)$. Otherwise the cheapest
$12$-class costs at most $\lfloor(w(R)-b\ell_{11})/a\rfloor$, and if that is at most $K$ the rule tries
it from $\mathcal K$. If not, either some $12$-class costs at most $K$, and these are tried from
$\mathcal K$, or every $12$-class costs more than $K$. In that second case the rule raises $\ell_{12}$ to
$K+1$ and tries the cheapest $11$-class from $\mathcal K'$, up to $\lfloor(w(R)-a(K+1))/b\rfloor$. If
that bound exceeds $K'$, the leaf goes to the shortest-first procedure.

\paragraph{Held-back class.} Suppose that in \cref{lem:sf} the smallest size $h$ in $\tau$ occurs only
once and $m=|\tau|\ge2$. That class is then never chosen. It is what is left at the end. Let
$y_1<\dots<y_m$ and $z_1<\dots<z_m$ be the $m$ smallest and the $m$ largest points of $R$. Every class has
span at least $G(h)$, and by \cref{lem:filter}(b) some class lies in each interval $[y_i,z_i]$. This gives
three more bounds.
\begin{enumerate}[label=(\roman*),nosep]
\item Every $z_i-y_i$ is at least $G(h)$, or there is no split.
\item For $i<m$, at least two classes lie in $[y_i,z_{i+1}]$, by the count in the proof of
\cref{lem:filter}(b). At most one of them is held back, so the first chosen class has span at most
$z_{i+1}-y_i$.
\item If $p<q$ and $z_p-y_q<G(h)$, no class fits in $[y_q,z_p]$, so the classes inside $[y_p,z_p]$ and
inside $[y_q,z_q]$ are different. One of them is not held back, so the first chosen class has span at
most $\max(z_p-y_p,\,z_q-y_q)$.
\end{enumerate}

\paragraph{Weight floor.} Profile $(1,1,1,1,1,1)$ of $\iv{124}$ also uses \cref{lem:floor}, with $t=12$
and $c=140$ ($282$ light sets).

\paragraph{Any mix of sizes.} The search of $\iv{146}$ uses a list for each smaller size $s$, sorted by
cost and complete up to a cap $K_s$. Let a node have uncovered set $U$ and $a_s$ classes of size $s$
left. For each size pick a position $i_s$ in its list, and let $\alpha_s(i_s)$ be the cost of the entry
there, or $K_s+1$ past the end. If $\sum_sa_s\alpha_s(i_s)>w(U)$, then some class of every split of $U$
is among the first $i_s$ entries of its list, since otherwise the classes would cost more than $w(U)$
together. So the node branches on those entries, taking the sizes in a fixed order, and continues each
list after the entry it chose. The positions can be chosen freely at every node. Positions that work
exist exactly when $\sum_sa_s(K_s+1)>w(U)$. Otherwise the node is passed on whole.

\paragraph{Small remainders.} A node passed on with at most $64$ points and few classes left is decided
by a direct search. One class is tested directly, and two by placing the points one at a time. With
three or more, let $a$ classes of the largest size be left and let $L$ be a lower bound on the total cost
of the others. The cheapest class of the largest size costs at most $(w(U)-L)/a$. The search tries every
listed set up to that cost, and also every Sidon subset of $U$ of that size whose cost lies between the
cap of the list and that bound.
It finds those by splitting $U$ into a lower and an upper half: Sidon sets $P$ and $Q$ in the two halves
form a Sidon set exactly when they share no difference and no distance between a point of $P$ and a
point of $Q$ is a difference of $P$ or of $Q$. All other nodes go to the exhaustive leaf procedure.



\begin{thebibliography}{12}

\bibitem{Dimitromanolakis2002}
A.~Dimitromanolakis.
\newblock Analysis of the {Golomb} ruler and the {Sidon} set problems, and
  determination of large, near-optimal {Golomb} rulers.
\newblock Diploma thesis, Technical University of Crete, 2002.

\bibitem{ErdosTuran1941}
P.~Erd{\H{o}}s and P.~Tur{\'a}n.
\newblock On a problem of {Sidon} in additive number theory, and on some
  related problems.
\newblock {\em J. London Math. Soc.}, 16(4):212--215, 1941.

\bibitem{EMRS2024}
M.~A. Espinosa-Garc{\'i}a, A.~Montejano, E.~Rold{\'a}n-Pensado, and J.~D.
  Su{\'a}rez.
\newblock {Sidon--Ramsey} and {$B_h$}-{Ramsey} numbers.
\newblock {\em Bol. Soc. Mat. Mex.}, 30(3):Art.~104, 2024.
\newblock \doi{10.1007/s40590-024-00676-7}.

\bibitem{EP2026}
M.~A. Espinosa-Garc{\'i}a and D.~Pellicer.
\newblock Update on {Sidon--Ramsey} numbers.
\newblock {\em Discrete Appl. Math.}, 378:120--124, 2026.
\newblock \doi{10.1016/j.dam.2025.07.002}.

\bibitem{Code}
Z.~Frazier.
\newblock Search, checker and Lean development for the Sidon--Ramsey numbers, release
  \texttt{sidon-ramsey/v4}.
\newblock \url{https://github.com/zfrzr/certified-combinatorics/tree/sidon-ramsey/v4/projects/sidon-ramsey}, 2026.

\bibitem{Data}
Z.~Frazier.
\newblock Certificates and run logs for ``The Sidon--Ramsey numbers $\mathrm{SR}(9)$,
  $\mathrm{SR}(10)$ and $\mathrm{SR}(11)$''.
\newblock Zenodo, 2026, \doi{10.5281/zenodo.25674826}.

\bibitem{LLXX2013}
M.~Liang, X.~Li, B.~Xiu, and X.~Xu.
\newblock On {Sidon--Ramsey} numbers.
\newblock {\em J. Comput. Theor. Nanosci.}, 10(4):884--887, 2013.
\newblock \doi{10.1166/jctn.2013.2784}.

\bibitem{Robinson1979}
J.~P. Robinson.
\newblock Optimum {Golomb} rulers.
\newblock {\em IEEE Trans. Comput.}, C-28(12):943--944, 1979.
\newblock \doi{10.1109/TC.1979.1675287}.

\bibitem{RRG2026}
E.~Rold{\'a}n-Pensado, M.~Raggi, and T.~Garibay.
\newblock Bounds for {Sidon--Ramsey} and van der {Waerden} numbers, 2026.
\newblock Preprint \arxiv{2611.41715}v2, 10 December 2026. Verification code:
  \url{https://github.com/mraggi/sidon-ramsey-verification}. Not refereed.

\bibitem{Shearer1990}
J.~B. Shearer.
\newblock Some new optimum {Golomb} rulers.
\newblock {\em IEEE Trans. Inform. Theory}, 36(1):183--184, 1990.
\newblock \doi{10.1109/18.50388}.

\bibitem{Shmalo2026}
Y.~Shmalo.
\newblock Nine {Sidon} sets do not partition $\{1,\dots,108\}$.
\newblock Preprint, version of 14 December 2026, \doi{10.5281/zenodo.25183403}. Not refereed.

\bibitem{Stevens2026}
S.~Stevens.
\newblock The eighth {Sidon--Ramsey} number is 83.
\newblock Supplement (\texttt{sr8/proof.pdf} and \texttt{sr8/README.md}, commit \texttt{7149da0}) to the
  verification code of~\cite{RRG2026}, 13 December 2026,
  \url{https://github.com/mraggi/sidon-ramsey-verification}. Not refereed.

\bibitem{Yang2026}
Y.-G. Yang.
\newblock The eight- and nine-colour {Sidon--Ramsey} numbers.
\newblock Preprint, Hexagon 2612.05269v2, 22 December 2026,
  \url{https://hexagonmath.org/2612.05269}. Not refereed.

\end{thebibliography}
\end{document}